\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=154mm,textheight=235mm,centering,headsep=7mm]{geometry}
\usepackage{amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\FF}{\mathbb F}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\cc}[1]{[X^{#1}]}
\newcommand{\bz}{\overline Z}

\newcommand{\ter}{\{0,1,-1\}}
\allowdisplaybreaks[1]
\hypersetup{pdfauthor={MoZiling8},pdftitle={Four Frobenius classes and a short obstruction to binary coefficient pairs}}
\begin{document}
\title[Four Frobenius classes and binary coefficients]{Four Frobenius classes and a short obstruction to binary coefficient pairs}
\author{MoZiling8}
\date{December 29, 2026. Research preprint, v1.0.0}

\begin{abstract}
We consider a reciprocal polynomial identity over $\mathbb F_5$
with two binary prefix conditions. For two prime-power components
we exclude all exponent pairs for which $5$ has half order on each
component and the two orders are coprime. We also treat certain repeated roots and a squarefree
three-prime family. The proof keeps integer multiplicities until
their powers of five have been moved into the exponents. At the
smallest remaining divisor, at most sixteen local differences suffice.
A separate support argument handles the two exceptional spacings.
The application is exact first-order denominator recovery for specified
rational Collatz cycles of height range $2n+2$.
\end{abstract}
\maketitle

\section{A polynomial problem}
All series in the proof are formal. Work over $\FF_5$ or its algebraic
closure. Write $P^*(X)=X^{\deg P}P(1/X)$ and use $h_s=\ord_s(5)$ when
$5\nmid s$. Consider odd $n>10$ and a monic $P$ of degree $n$ such that
\begin{equation}\label{pair}
 P(0)=P(1)=1,\qquad P(X)P^*(2X)=(1-X^n)(1-2^n X^n).
\end{equation}
Write $p_j=\cc{j}P$, $q_j=\cc{j}P^*$ and set negative indices to zero.
The prefix conditions are $p_j=q_j=0$ for $1\le j\le5$ and
\begin{equation}\label{dig}
 a_j=p_j+\sum_{i=0}^{j-3}p_i\in\{0,1\},\quad
 b_j=q_j+q_{j-1}+\sum_{i=0}^{j-3}q_i\in\{0,1\}
 \quad(0\le j<n).
\end{equation}
Empty sums vanish. We use only these low digits, without assuming an
integer orbit for the main result.

\begin{theorem}\label{T}
There is no such polynomial in any of the following cases.
\begin{enumerate}
\item $n=p^\alpha q^\beta$ for distinct odd primes $p<q$ other than
$5$, $\alpha,\beta\ge1$, and
\begin{equation}\label{half}
 h_{p^\alpha}=\varphi(p^\alpha)/2,\qquad
 h_{q^\beta}=\varphi(q^\beta)/2,\qquad
 \gcd(h_{p^\alpha},h_{q^\beta})=1.
\end{equation}
\item $n=5^A p^\alpha q^\beta$, $A\ge1$, under the same hypotheses
and $p,q>80\cdot5^A$.
\item $n=uvw$ for distinct odd primes other than $5$,
$h_u=(u-1)/2$ odd, $h_v=v-1$, $h_w=w-1$,
$\gcd(h_v,h_w)=2$ and $\gcd(h_u,h_vh_w)=1$.
\end{enumerate}
\end{theorem}

The half-order hypothesis concerns the actual prime powers. For
example $(p,q)=(11,29)$ and $(419,421)$ satisfy \eqref{half} for
all positive exponents. The orders modulo these four primes are
$5,14,209,210$, respectively, and the corresponding powers of $5$
modulo their squares are $100,175,36035,56836$. Binomial expansion
therefore multiplies the order by the prime at each lift. The second
pair also gives $n=5\cdot419^\alpha421^\beta$ in part (2). Part (3)
includes $11\cdot3\cdot7$. In contrast $h_{29^2}$ and $h_{59}$ share
a factor $29$ although $h_{29}$ and $h_{59}$ are coprime.

Grouping irreducible factors by cyclotomic cosets is standard, including
for repeated roots \cite{WZ,HS}. Here a common choice on a whole layer of
roots is unavailable. We combine the four classes with the requirement
that consecutive coefficients recovered from \eqref{dig} differ by at
most one. The initial reduction in the next section is included for
self-containment and is shared with \cite{Height}. The proof starting
with the integer decomposition does not require that companion paper.

\section{First changes and two exceptional multipliers}
Let $t$ be the first positive index with $p_t$ or $q_t$ nonzero.
Since $P(1)=1$, $P\ne1+X^n$. Reflection gives $2t<n$.
For $j<2t$, $j>0$, relation \eqref{pair} gives $p_j+2^j q_j=0$.
In particular
\begin{equation}\label{start}
 t\ge6,\quad t\equiv2\bmod4,\quad p_t=q_t=-1,\quad
 \{p_{2t},q_{2t}\}=\{0,1\}.
\end{equation}
Indeed at $t$ the old bits are both one. Thereafter up to $2t-1$
only simultaneous switches at $2\bmod4$ can occur. To check the
induction, earlier switches are separated by at least four. Before
the new terms are added, the two right sides in \eqref{dig} are
bits, equal at even indices. At odd indices the multiplier $\pm2$
prevents nonzero changes, and at multiples of four opposite changes
from equal bits are impossible. A simultaneous switch simply toggles
the cumulative sum. At $2t$ the first cross term gives $p_{2t}+q_{2t}=1$
from equal old bits. In particular $p_1=p_2=p_4=p_8=0$.

Write $n=eN$ with $e=5^A$, $5\nmid N$. The $N$th roots of unity
$\mu_N$ are disjoint from $3\mu_N$ as $N$ is odd. If $b(\xi)$ is the
multiplicity of $3/\xi$ in $P$, that of $\xi$ is $e-b(\xi)$ by
\eqref{pair}. We have $b(1)=e$, $b(\xi^5)=b(\xi)$ and
\begin{equation}\label{Z}
 Z=\frac P{1-X^n}=\prod_{\xi\in\mu_N}
 \left(\frac{1-2\xi X}{1-\xi^{-1}X}\right)^{b(\xi)},\qquad
 \bz=\frac{P^*}{1-X^n},\qquad Z(X)\bz(2X)=1.
\end{equation}
We can exclude $2\equiv\pm5^i\bmod N$ as follows. Set
$L=\prod_\xi(1-\xi X)^{b(\xi)}$, $R=\prod_\xi(1-\xi^{-1}X)^{b(\xi)}$,
$D_0=L/R$, $J=L(-X)/R(X)$. Multiplying $Z(\omega Y)$ over
$\omega^s=1$, $Y^s=X$, raises each linear parameter to power $s$.
For $s=4$ this gives $D_0$, and for $s=2$ it gives $J(X)$ or
$1/J(-X)$, by the congruence and Frobenius invariance.
Write $t=2l$ with $l$ odd. By \eqref{start}, the twofold product
starts with $1-2X^l$ and the fourfold product with
$1+(4p_{2t}-2)X^l$. In the latter product singles below $2t$ cancel
and the first pairs have phase sum $-2$. Thus $\cc l J=-2$ and
$\cc l D_0=\pm2$ without lower positive terms. Yet
$Z(X)Z(2X)=J(X)D_0(2X)$ requires $2^l\cc l D_0=2$, a contradiction.

\section{Integer multiplicities and the least divisor}
In all three cases the quotient
$G=(\ZZ/N\ZZ)^\times/\langle5\rangle$ is a product of two groups
of order two. In (1) and (2) the coprimality of the orders lets
Frobenius act independently in each coordinate. A local half-order
subgroup is the square subgroup of the cyclic unit group and
contains the entire kernel of reduction to the prime. In (3) the
$u$-coordinate gives one sign. At $v,w$ every unit is a power of $5$,
and two exponents come from a common exponent exactly when their
parities agree. This supplies the other sign, independently of $u$.
In every case $-1$ has nontrivial image since one local order is odd.
By the preceding exclusion we may label the classes
\[
 1,\quad 2,\quad -1,\quad -2\qquad\text{by}\qquad 0,\quad1,\quad2,\quad3 .
\]
Write $\lambda$ for the label and $\oplus$ for bitwise exclusive or.
These four representatives still cover all classes on every divisor of
$N$ by surjectivity of reduction.

\begin{lemma}\label{decomp}
There are factors $U_D\in\FF_5(Y)$ with constant term one such that
\begin{equation}\label{de}
 Z(X)=\prod_{D\mid n}U_D(X^D),\qquad
 U_D(Y)=\prod_{\eta\ {\rm primitive}\ R_d{\rm th}}
 \left(\frac{1-2^D\eta Y}{1-\eta^{-1}Y}\right)^{m_{D,\eta}},
\end{equation}
where $D=5^j d$, $5\nmid d$, $R_d=\operatorname{rad}(N/d)$ and
$\operatorname{rad}(1)=1$. The exponents are Frobenius invariant
integers, each zero or prime to $5$, and some exponent is nonzero.
\end{lemma}
\begin{proof}
For each $s^f\parallel N$ separate the $s$-component of a root.
Group the components of order $s^{i+1}$, $0\le i<f$, by their
$s^i$th powers, each a nontrivial $s$th root. Use $1$ as base point.
On every product of these groups $b$ is constant. In cases (1),(2)
this uses the full reduction kernel in each coordinate with the
other fixed, and in (3) each group is a singleton.

In each coordinate expand a function as its value at $1$ plus
the sum over nonbase groups of their indicators times the difference
from that value. For a constant term leave the coordinate free and
put $i=f$. Multiplying the indicators gives the entire fiber
$\xi^d=\eta$, with $d=\prod s^i$ and $\eta$ primitive of order $R_d$.
Indeed the complementary factor $d/s^i$ is invertible modulo $s$.
Every such fiber has $d$ elements. This gives an integer expansion
of $b$ in these indicators. A coefficient $B_{d,\eta}$ with $k>0$
constrained coordinates is an alternating difference with
$2^{k-1}$ terms of each sign. Thus $|B_{d,\eta}|\le4e$.
The completely free coefficient is $b(1)=e$.

On a fiber the product of the ratios in \eqref{Z} equals
$(1-2^d\eta X^d)/(1-\eta^{-1}X^d)$. For nonzero $B_{d,\eta}=5^j m$
with $5\nmid m$, $j\le A$ by the bound. In characteristic five move
$5^j$ into the powers, replacing $d$ by $D=5^j d$ and $\eta$ by
$\eta^{5^j}$. This is injective on the indexed terms and preserves
Frobenius invariance. It proves \eqref{de}, allowing negative exponents.
\end{proof}

Choose the least $D$ with a nonzero exponent. Write $U=U_D$,
$v=2^D=\pm2$, and define $V_E$ by $U_E(Y)V_E(2^E Y)=1$ for every $E$.
Thus $\bz=\prod_E V_E(X^E)$. Put
\begin{equation}\label{mom}
 T_i=\sum_\eta m_{D,\eta}\eta^i,\quad
 [Y^i]YU'/U=T_{-i}-v^i T_i,\quad
 (x,y,z,w)=(T_1,T_2,T_{-1},T_{-2}).
\end{equation}
These moments lie in $\FF_5$ and depend only on the Frobenius class.
The vector is nonzero. In fact, on the primitive $R_d$th roots the
matrix of evaluations by unit exponents is invertible. For a prime
$s$ this is $(\zeta^{ij})_{1\le i,j<s}$, Vandermonde after removing
one nonzero factor per column. For squarefree $R_d$ the Chinese
remainder theorem gives their tensor product up to permutations.
For $R_d=1$ the matrix is $(1)$. At least one unit moment survives,
so one of the four entries is nonzero.

\begin{lemma}\label{least}
We have $D>1$ and $R_d$ still has all four classes.
\end{lemma}
\begin{proof}
Below $2D$ any nonconstant contribution to either series must be
the linear term of a single factor at its own odd index. By
\eqref{start} all such terms vanish, so $t\ge2D$ and $4D<n$.
At $D,2D,4D$ only $U$ and its partner can contribute. Indeed a
single contributing divisor at $4D$ must divide $D$ as it is odd,
and two distinct contributing factors would each have to supply
$2D$, also impossible. Put $u_i=[Y^i]U$. Then
\[
 u_1=0,\quad u_2\in\{0,-1\},\quad
 u_4=0\ \text{if }u_2=0,\qquad u_4\in\{0,1\}\ \text{otherwise}.
\]
Here $4D$ is a multiple of four, so its coefficient is zero if
$4D<2t$. Since the class of $4$ is trivial, \eqref{mom} gives
\begin{equation}\label{low}
 z=vx,\qquad y+w=2u_2,\qquad z-x=4u_4-2u_2^2.
\end{equation}
If the projected quotient has order at most two and $-1$ is trivial,
$z=x,\ w=y$ force all entries zero. Otherwise $y+w=x+z$.
For $u_2=0$ again all vanish. For $u_2=-1$, $x+z=-2$ and $z=vx$
give $z-x=\pm1$, contrary to the last equation requiring $\pm2$.

If $D=1$, the coefficients of $XZ'/Z$ at $1,2,4,8$ vanish by
\eqref{start}. Larger odd divisors do not enter the logarithmic
derivative there. Thus $z=vx$, $w=-y$, $z=x$, $w=y$, impossible.
\end{proof}

In (3), losing any one prime leaves at most two classes, which proves
that case. In (1),(2) both primes must remain, so $R_d=pq$ and
$n/D\ge pq$. The half-order primes satisfy $p,q\ge11$ by checking
$3,7$. Thus $D\ge5$ and $16D+3<n$.

\section{A local calculation}
For all divisors $E$ of $n$ divisible by $D$ take the products
\[
 U^\circ(Y)=\prod_{D\mid E} U_E(Y^{E/D}),\qquad
 V^\circ(Y)=\prod_{D\mid E} V_E(Y^{E/D}).
\]
They satisfy $U^\circ(Y)V^\circ(vY)=1$. Denote their coefficients
by $r_i,s_i$ and put $c_i=[Y^i]Y(U^\circ)'/U^\circ$.
For $1\le i\le16$ except $11,13$ we have
\begin{equation}\label{ci}
 c_i=T_{-i}-v^iT_i .
\end{equation}
In fact a higher factor contributes only at multiples of $E/D$.
The derivative is zero if $5\mid E/D$. All other nontrivial ratios
have prime divisors at least $11$. In particular $r_1,r_2,r_4$ are
$u_1,u_2,u_4$. For unit $i$ write $T_i=X_{\lambda(i)}$ with
$(X_0,X_1,X_2,X_3)=(x,y,z,w)$ and put $a=\lambda(3), b=\lambda(7)$.

\begin{lemma}\label{sixteen}
It is impossible that $r_i,s_i\in\ter$ for all $1\le i\le16$.
For $(a,b)\in\{(1,0),(3,0),(0,3)\}$ it is already impossible through $7$.
\end{lemma}
\begin{proof}
Take $v=2$ by swapping the series if necessary. This replaces
$T_i$ by $T_{-i}$ and $v$ by $v^{-1}$ in \eqref{ci}, leaving the
initial restrictions valid by \eqref{start}. All odd positions tested
must vanish. Inductively at odd $i$ the product relation gives
$r_i+2^i s_i=0$, and both are in $\ter$.
Consequently $c_3=c_7=0$ and each of $a,b$ is a label $j$ satisfying
$X_{j\oplus2}=3X_j$.

If $r_2=0$, \eqref{low} gives $x=z=0$, $y=-w\ne0$. Hence
$a,b\in\{0,2\}$, $c_6=y+w=0$ and $r_6=0$. Also
$c_8=w-y\ne0$ forces $r_8=\pm1$. Now $c_{16}=z-x=0$ gives
$16r_{16}=8r_8^2$ in $\FF_5$, hence $r_{16}=3$, impossible.
If $r_2=-1$, let $\epsilon=r_4\in\{0,1\}$. Then
\[
 x=4\epsilon-2,\quad z=2x,\quad w=3-y.
\]
The allowed labels are $2$, as well as $1$ if $y=2$ and $3$ if $y=1$.
In particular label $0$ is impossible. This proves the shorter assertion
in both cases using only $c_3,c_7$ and \eqref{low}.

For completeness we show the small remaining calculation. Use residues
$0,1,4$ for $\ter$. Write $P_j=r_{2j}$, $Q_j=s_{2j}$,
$C_j=c_{2j}$, $P_0=Q_0=1$. Then $P_1=Q_1=4$,
$P_2=\epsilon$, $Q_2=1-\epsilon$. For $1\le j\le8$ use
\begin{align}
 C_j&=X_{\lambda(2j)\oplus2}-(-1)^j X_{\lambda(2j)},\nonumber\\
 2jP_j&=C_j+\sum_{i=1}^{j-1} C_i P_{j-i},\qquad
 Q_j=(-1)^{j+1}\left(P_j+\sum_{i=1}^{j-1}(-1)^i Q_iP_{j-i}\right).
 \label{rec}
\end{align}
The eight labels, in order, are $1,0,a\oplus1,1,1,a,b\oplus1,0$.
Only $P_5$ needs a free choice, with its equation still enforced.
Of the fourteen initial triples $(\epsilon,y,a)$ the following are
exactly those through index eight. Each entry $ij$ denotes the pair
of residues $i,j$. A dash skips the next pair after a failed test.
\[
\begin{array}{ccc|cc|ccc}
\toprule
\epsilon&y&a&6&8&\multicolumn{3}{c}{10,\ 12\text{ for }P_5=0,\ 1,\ 4}\\
\midrule
0&0&2&04&01&04,24&10,13&43,-\\
0&1&2&04&10&01,12&12,-&40,23\\
0&1&3&10&04&02,-&13,-&41,14\\
1&2&2&40&01&04,32&10,21&43,-\\
1&3&2&40&10&01,31&12,-&40,42\\
\bottomrule
\end{array}
\]
Thus only $(\epsilon,y,a,P_5)=(0,1,3,4)$ survives. For $b=2$ the pairs
at $14,16$ are $00,23$. For $b=3$ they are $44,34$. Both fail.
The supplementary script \texttt{shortcheck.py} recomputes the table
by multiplying the derivative by the reciprocal series.
\end{proof}

\section{Recovering the differences}
Let $\mathcal S$ be the additive semigroup generated by divisors
$E\mid n$ with $E\ge D$, including zero as the empty sum.
By \eqref{de}, below $n$ both sequences $p_j,q_j$ are supported
on $\mathcal S$. The differences of the observed bits are
\begin{equation}\label{diff}
 a_j-a_{j-1}=p_j-p_{j-1}+p_{j-3},\qquad
 b_j-b_{j-1}=q_j-q_{j-2}+q_{j-3}\qquad(3\le j<n).
\end{equation}
Use $L=16$ or the shorter length $7$ of Lemma~\ref{sixteen}.
For every $1\le k\le L$ it suffices that
\begin{enumerate}
\item every representation of $kD$ uses only multiples of $D$,
\item at least one of the two triples just before and just after
$kD$ is disjoint from $\mathcal S$.
\end{enumerate}
The first property yields $r_k=p_{kD}$ and $s_k=q_{kD}$. The
second lets us read these coefficients as differences of bits by
using \eqref{diff} at $kD$ or $kD+3$. These are actual differences
and therefore belong to $\ter$ in the field.

Failure of either property implies a positive relation
\begin{equation}\label{bad}
 \sum_E c_E E=BD,\quad c_E\in\ZZ_{\ge0},\quad 1\le B\le5L,
 \qquad c_E>0\ \text{for some }D\nmid E .
\end{equation}
For the first property $B=k$. For the second, if $kD-i,kD+j$
belong to $\mathcal S$, $1\le i,j\le3$, multiply the representations
by $j/g,i/g$ respectively, $g=\gcd(i,j)$. This gives
$B=k(i+j)/g\le5L$. Both representations use nonmultiples since
$D\ge5$.

\subsection*{Large primes}
First take $e=1$. Divide \eqref{bad} by $D$. Nonintegral ratios
reduce to $p^i/q^j$ or $q^j/p^i$ with $i,j>0$, all exceeding one.
The sums in the two groups are separately integral by coprimality
of the denominators. In the first group $i\ge2$ as $p<q$, so its
nonzero sum would be a positive multiple of $p^2>80$. The second
group has sum divisible by $q$. Thus $q>80$ suffices.

In part (2) multiply the divided relation by $e$ and write
$E=5^i d'$, $D=5^j d$. Each ratio becomes $5^{A+i-j}d'/d$.
If $d'/d$ is an integer greater than one, this exceeds $80e$.
If it equals one, $E\ge D$ implies $D\mid E$. A reduced fraction
with numerator one is excluded by $E/D\ge1$ and $p,q>80e$.
The only remaining nonintegral types in $d'/d$ have a power of one
prime in the numerator and of the other in the denominator. After
multiplication by $e$ each group still has integral sum, divisible
by its numerator prime. Both primes exceed $80e$, a contradiction.

\subsection*{Small primes}
In part (1) the half-order primes up to $80$ are
$11,19,29,41,59,61,79$. Check by multiplying $5$ until the first
return to one. Keep pairs with coprime orders and compare the two
quadratic characters of $1,2,-1,-2$ to retain four classes.
Reduction kernels already lie in the local subgroups, so larger
exponents cannot add pairs. This yields
\[
\begin{array}{cc|cc|c}
\toprule p&q&a&b&L\\\midrule
11&29&3&2&16\\
11&79&3&2&16\\
19&29&1&0&7\\
29&59&3&0&7\\
29&79&3&2&16\\
59&61&0&3&7\\
59&79&3&3&16\\\bottomrule
\end{array}
\]
Since $q>L$ the first property always holds. For $q=59,61$ use
$q>5L$. For $q=79$ we need $B=79$ or $80$. The former cannot equal
$k(i+j)/g$, and the latter requires $k=16$ with weights $2,3$.
The nonintegral group then takes $79$, leaving one, impossible since
the integer terms have weights at least two.

Suppose $q=29$. Write the nonintegral sum as $h q$.
For $p=11$ we have $h\le2$ and for $p=19$ we have $h\le1$, so $hp<q$.
Since $q<p^2$, all ratios with numerator $q$ are $q/p$. If their
total weight is $c$, division by $q$ and reduction modulo $q$ gives
$c\equiv hp\bmod q$, with $0\le c\le hp$. Thus $c=hp$ accounts for
the full sum. Before combining the two sides all terms were multiples
of $D$ or equal to $qD/p$. Consequently $p\mid D$ and $D/p$ divides
both offsets $i,j$. Its prime divisors would be at least $11$, hence
$D=p$.

\subsection*{The two remaining spacings}
For $D=p=11,19$ and $q=29$ we prove the required bit differences
directly. Now $\mathcal S=\langle p,29\rangle$ and each product in
\eqref{de} and its partner can be grouped as a series in $X^p$ times
one in $X^{29}$. Let $J$ be the first odd index with either coefficient
nonzero, if one exists through $H'=pL+3<p\cdot29$.
It must be a multiple of $p$ or $29$. Indeed the least odd term
of the two factors in each product cannot tie below $p\cdot29$,
and neither factor has a lower odd term to combine with a positive
even degree. The relation $Z(X)\bz(2X)=1$ gives
$p_J+2^J q_J=0$, impossible if both belong to $\ter$.

Here is a direct check of that membership. The full list of possible
$J$ and the sublist with $J-3\in\mathcal S$ are
\[
\begin{array}{c|l|c}
 p&J& J\text{ with }J-3\in\mathcal S\\ \hline
11&11,29,33,55,77,87,99,121,143,145,165&87,145\\
19&19,29,57,87,95,133&\varnothing
\end{array}
\]
For example membership of $z$ is checked by testing $z-29i$ for
nonnegative divisibility by $p$ with $0\le i\le\lfloor z/29\rfloor$.
If $J-3$ is absent, \eqref{dig} and earlier odd zeros give
$p_J=a_J-a_{J-2}$ and $q_J=b_J-b_{J-1}$.
For $87,145$ at $p=11$, both $J-1$ and $J-5$ are absent, giving
$p_J=a_J-a_{J-3}$ and $q_J=b_J-b_{J-2}$ instead. This excludes $J$.
At every even $j=kp$, \eqref{diff} now gives
$p_j=a_j-a_{j-1}$ and $q_j=b_{j+3}-b_{j+2}$ by odd vanishing.
Odd positions already vanish. The first property and
Lemma~\ref{sixteen} finish the proof of Theorem~\ref{T}.

\clearpage
\section{Application and a squarefree variant}
For a primitive word $s$ of weight $K$ and length $n$ with
$2^n>3^K>1$, let $2z_{i+1}=3^{s_i}z_i+s_i$ be the cyclic solution.
Let $Q$ be its common reduced denominator and $Q_1$ the least common
denominator of $\sum_i z_i$ and $\sum_i s_{i+j}z_i$ over all shifts.
Write $H$ for the range of $n\sum_{j<i}s_j-Ki$ over one period.

\begin{corollary}
If $\gcd(n,K)=1$ and $H=2n+2$, then $Q_1=Q$ for the three families
of Theorem~\ref{T}. This also holds for $n=pq$ with distinct odd
primes different from $5$ and $\varphi(n)/h_n\le4$.
\end{corollary}
\begin{proof}
The quartic reduction and coefficient identities of
\cite[Lemma 4 and Proposition 5]{Height} show that $Q_1<Q$ forces
$Q/Q_1=5$, odd $n$, and a polynomial satisfying \eqref{pair} and
\eqref{dig} with the first five positive coefficients on each end zero.
In particular $n>10$ by the first change. This gives the first assertion.

For the last assertion, if both local orders are even, the product
of roots of $P$ raised to $n$ gives $3^{n\sum b(\xi)}=-1$, forcing
an even sum. But $b(1)=1$ and all other orbits have even size.
Otherwise $-1\notin\langle5\rangle$. By the multiplier exclusion,
$1,2,-1,-2$ represent the four classes and $4\in\langle5,-1\rangle$,
even if the quotient is cyclic. Put $C_j=\sum_\xi b(\xi)\xi^j$.
The logarithmic derivative of \eqref{Z} at $1,2,4,8$ gives
$C_{-1}=2C_1$, $C_{-2}=-C_2$, $C_{-4}=C_4$, $C_{-8}=C_8$.
The last two give $C_{-1}=C_1$ and $C_{-2}=C_2$, so all unit moments
vanish. For $x\in\mu_p,y\in\mu_q$ Fourier inversion expresses
$b(xy)=n^{-1}\sum_{j=0}^{n-1}C_j x^{-j}y^{-j}$ as a sum of two
one-variable functions. Every rectangular difference is zero modulo
five and hence as an integer since $b$ is binary. Two unequal rows
therefore have constant nonzero difference, making both constant,
and then every row constant. If all rows coincide the other coordinate
alone matters. In either event \eqref{Z} gives $P\in\FF_5[X^s]$ for
$s=p$ or $q$ by multiplying full fibers of $\mu_s$.

Finally, the integer height identities in \cite[Eq.~(1)]{Height}
give $a_K=b_K=1$ and $a_{K-i}=b_{K-i}=0$ for $1\le i\le3$,
since $a_j=b_j=1$ for $3\le j\le5$. The prefixes \eqref{dig} come
from $C P$ and $(C+X)P^*$ with $C=1+X^3/(1-X)$. If $s\ge5$ the
offsets of $(1-X^s)C$ are $0,3,\ldots,s-1,s+1,s+2$, once per residue.
The nonzero offset for $K$ forces another one in the preceding three
places because $s\nmid K$. If $s=3$ the two offset sets are
$\{0,4,5\}$ and $\{0,1,5\}$. For $K\equiv1\bmod3$ use the second,
and for $K\equiv2\bmod3$ use the first. Both force a preceding one.
\end{proof}

These results address restricted cases of the single-tag problem
\cite{FC}. Neither the general height reduction nor arbitrary
Frobenius quotients follow from the local calculation.

\section*{Contributions and verification}
MoZiling8 set the research direction, posed the questions and requested
proof checks and a literature search. OpenAI Codex (GPT-6) developed the
arguments, wrote and ran the code, searched the literature and drafted
the paper. This work was generated primarily by AI. The same AI system
performed the internal checks. No independent human verification, peer
review or formal verification is claimed. The \href{https://github.com/MoZiling8/collatz-four-classes/releases/tag/v1.0.0}{verification package}
contains the source, checks and their expected outputs.


\begin{thebibliography}{9}
\bibitem{HS} A. A. Alhomaidhi and S. H. Saif, \emph{Repeated-root
constacyclic codes of length $np^s$ from half-cyclotomic defining sets},
\href{https://doi.org/10.3390/math14142488}{Mathematics \textbf{14} (2026), 2488}.
\bibitem{FC} Esythium, \emph{Collatz, fourth collection},
\href{https://github.com/Esythium/goldbach-proofs/blob/81383d9309ac41c5b3953143aacb23966b77c02f/research/proposals/collatz-round4/guides/integer-single-tag.md}{single-tag problem FC6}, GitHub revision \texttt{81383d9}.
\bibitem{Height} MoZiling8, \emph{Height polynomials and first-order denominator recovery on rational Collatz cycles},
\href{https://github.com/MoZiling8/collatz-height-polynomials/releases/tag/v1.0.0}{companion preprint, v1.0.0} (2026).
\bibitem{WZ} H. Wu and L. Zhu, \emph{Repeated-root constacyclic codes of
length $p_1p_2^t p^s$ and their dual codes},
\href{https://doi.org/10.3934/math.2023644}{AIMS Math.\ \textbf{8} (2023), 12793--12818}.
\end{thebibliography}
\end{document}